\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{tikz}
\usepackage{needspace}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\hypersetup{
  pdftitle={Parameterised complexity of graph homomorphism to odd cycles},
  pdfauthor={Jason Davies},
  pdfsubject={Parameterised complexity and a Lean-checked List Colouring reduction},
  pdfkeywords={graph homomorphism, odd cycle, treewidth, pathwidth, feedback vertex set, Lean}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\tw}{tw}
\DeclareMathOperator{\pw}{pw}
\DeclareMathOperator{\fvs}{fvs}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\title{Parameterised complexity of graph homomorphism to odd cycles}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\nolinkurl{jason@jasondavies.com}}}}
\date{November 18, 2026}
\begin{document}
\maketitle

\begin{abstract}
A nonbipartite graph has an odd-cycle core precisely when it maps to its
shortest odd cycle. Core recognition and homomorphism to an input odd
cycle are both XNLP-complete
for the width of a supplied path decomposition, XALP-complete for the
width of a supplied tree decomposition, and W[SAT]-hard and in W[P] for
feedback vertex number. Hardness persists on connected, 2-degenerate
$N$-vertex sources of girth $\Omega(N^{1-\varepsilon})$ for any fixed
$0<\varepsilon<1$.
Our reduction encodes lists by cycles sharing an edge. On inputs with an
edge it increases treewidth and feedback vertex number by exactly two.
Lean~4 checks this structural transfer.
For feedback \emph{edge} number $r$, we compute the exact circular
chromatic number in $2^{O(r)}$ time up to polynomial factors, which gives
the same upper bound for both decision problems.
\end{abstract}

\section{Introduction}
Does a nonbipartite graph $G$ map to its shortest odd cycle $C_h$?
Gerards studied this question for graph homomorphisms~\cite{gerards1988}.
It is also a recognition problem. The \emph{core} of a finite graph is its
smallest homomorphically equivalent subgraph, unique up to isomorphism.
If $G\to C_h$, the inclusion $C_h\to G$ gives equivalence, and $C_h$ is
a core because every endomorphism of an odd cycle is an automorphism
(Lemma~\ref{lem:rigid}). Conversely, if the core is $C_\ell$ for some
odd $\ell$, then $C_\ell\to G$ gives an odd closed walk containing an
odd cycle, so $h\leq\ell$. Composing $C_h\to G\to C_\ell$ gives
$\ell\leq h$ by the same argument in $C_\ell$. Thus $\ell=h$.
Bipartite graphs have no odd-cycle core.

\begin{theorem}\label{thm:main}
Consider two decision problems on a finite simple undirected graph $G$.
\begin{itemize}
\item Does $G$ have an odd cycle as its core?
\item Given also an odd $n\geq5$ in binary, does $G\to C_n$?
\end{itemize}
Each problem is XNLP-complete for the width of a supplied path decomposition,
XALP-complete for the width of a supplied tree decomposition, and
W[SAT]-hard and in W[P] for $\fvs(G)$. All three hardness bounds hold
on connected, 2-degenerate graphs of girth $\Omega(|V(G)|^{1-\varepsilon})$
for every fixed $0<\varepsilon<1$.
\end{theorem}

Deleting edges leads to a different algorithm. If deleting $r$ edges
leaves a forest, both problems are solvable in $2^{O(r)}$ time up to
polynomial factors. In fact we can compute the exact circular chromatic
number $\chi_c(G)$ within this bound (Theorem~\ref{thm:edge-alg}).
For odd $h\geq3$, the test $G\to C_h$ is the circular-colouring threshold
$\chi_c(G)\leq 2h/(h-1)$~\cite{zhu2001}. If $h$ is the odd girth of
$G$, inclusion of $C_h$ gives the reverse inequality. Core recognition
therefore tests equality in this lower bound. Corollary~\ref{cor:relative-girth}
also gives polynomial time for both problems at girth
$\Omega(N\log\log N/\log N)$.

The hardness proofs encode List Colouring in the geometry of an odd cycle.
All reference cycles share an ordered edge $AB$. Its image determines
the coordinates in every copy. A path from an input vertex to a forbidden
coordinate then excludes exactly that colour. Each forbidden occurrence
gets its own copy and path. Deleting $A,B$ exposes a subdivision of the
input graph with trees attached. Contracting selected paths instead gives
the input graph joined to the edge $AB$. These two views of the same graph
give matching upper and lower bounds.

\begin{theorem}\label{thm:transfer}
There is a polynomial-size, logspace reduction from List Colouring on a
graph $F$ to $G\to C_n$, with $n$ odd and $n\geq5$, such that
\[
 \tw(G)\leq\max\{\tw(F)+2,3\},\qquad
 \pw(G)\leq\pw(F)+6,\qquad
 \fvs(G)\leq\fvs(F)+2.
\]
Supplied tree or path decompositions can be transformed within the same
resource bounds. For every feedback vertex set $S$ of $F$, the construction
specifies a feedback vertex set of $G$ of size $|S|+2$. If $F$ contains an edge, then the treewidth and
feedback vertex number bounds are exact:
$\tw(G)=\tw(F)+2$ and $\fvs(G)=\fvs(F)+2$.
\end{theorem}

Theorem~\ref{thm:main} also gives hardness for minimum width by forgetting
the supplied decomposition. Amarilli asked whether bounding the treewidths
of both input graphs makes homomorphism fixed-parameter
tractable~\cite{amarilli2016}. Here the target always has treewidth and
pathwidth two. Since XNLP-hardness implies W[$t$]-hardness for every fixed
$t\geq1$~\cite[Lemma~2]{bgns2024}, the reduction gives W[1]-hardness for
the maximum of the two treewidths even on these targets.

\paragraph{Prior work and attribution.}
In May 2025 Amarilli reported workshop reductions indicating
W[1]-hardness for the parameter $\max\{\tw(G),\tw(H)\}$~\cite{amarilli2016}.
Amarilli later clarified (personal communication) that the reduction from
$k$-Clique produces a homomorphism instance $G\to H$ with source pathwidth
$\pw(G)=k$ and target pathwidth $\pw(H)=2$. Thus the workshop reduction
already gives W[1]-hardness for source pathwidth with a target of pathwidth
two. Our reduction from List Colouring takes $H$ to be an odd cycle and
yields the completeness results for supplied decompositions in
Theorem~\ref{thm:main}.

We use the XNLP-completeness of List Colouring for
pathwidth~\cite[Theorem~15]{bgns2024} and its XALP-completeness for
treewidth~\cite[Theorem~8]{bggpp2022}.
For feedback vertex number, Bodlaender, Groenland and Pilipczuk obtained
W[3]-hardness for List Colouring and W[SAT]-hardness for Binary
CSP~\cite[Table~1]{bgp2023}. Their Binary CSP reduction certifies the truth
of subformulas by propagating choices down a formula tree
\cite[Lemmas~11 and~14]{bgp2023full}. In
Theorem~\ref{thm:list-feedback} we express that propagation with colour
lists and ordinary edges, strengthening the W[3] lower bound for List
Colouring in~\cite[Corollary~34]{bgp2023full}.

Piecyk and Rz\k{a}\.{z}ewski studied cutwidth and feedback vertex number for
list homomorphism. Their conditional cutwidth bounds also apply to ordinary
homomorphism for odd-cycle targets~\cite{pr2021}. For each fixed odd cycle
our reduction transfers algorithms in the opposite direction, from ordinary
homomorphism to List Colouring with a fixed palette
(Remark~\ref{thm:fixed}).
Carbonnel gives single-exponential-time, polynomial-space algorithms measured
in the number of source vertices for target families excluding a topological
minor, together with improved randomised bounds for fixed odd-cycle
targets~\cite[Theorems~1 and~2]{carbonnel2026}. These bounds concern source
order rather than the structural parameters studied here.

Disequality and list gadgets for projective cores are developed by Okrasa and
Rz\k{a}\.{z}ewski~\cite[preprint version, Lemma~17 and Proposition~19]{or2021}; their fixed-target
width overhead may depend on the target. Kostochka, Ne\v{s}et\v{r}il and
Smol\'ikov\'a prove NP-completeness of fixed-$H$ colouring on 2-degenerate
sources for nonbipartite triangle-free $H$~\cite[Theorem~1.3]{kns2001}.
Here the elimination of lists is uniform and polynomial-size, with additive
structural overhead independent of the target length for all three parameters.
The single-link reference copies provide the feedback vertex guarantee as well
as connected sources of prescribed large girth.

\section{Properties of odd cycles}
\paragraph{Conventions.}
All graphs are finite, simple, and undirected. Path length counts edges.
A tree decomposition consists of a nonempty tree $T$ and bags
$(B_t)_{t\in V(T)}$ covering the graph's vertices and edges, such that
the bags containing any given vertex induce a connected subtree of $T$.
Its width is $\max\{0,\max_t |B_t|-1\}$. A path decomposition has a path as
its index tree. The parameters $\tw$ and $\pw$ are the minimum widths
over tree and path decompositions, respectively.
Thus the empty graph has width zero, witnessed by a single
empty bag. A feedback vertex set is a set whose
deletion leaves a forest, and $\fvs$ denotes its minimum cardinality.

We identify $V(C_n)$ with $\Z/n\Z$, with consecutive residues adjacent.
Throughout this section $n\geq3$ is odd.

\begin{lemma}[Rigidity]\label{lem:rigid}
Every homomorphism $f:C_n\to C_n$ has the form
$f(x)=r+\varepsilon x$, where $r\in\Z/n\Z$ and
$\varepsilon\in\{1,-1\}$. In particular, fixing the ordered edge $(0,1)$
fixes every vertex.
\end{lemma}
\begin{proof}
Choose the integer increment $+1$ or $-1$ for each of the $n$ consecutive
steps of the image walk. Their sum is a multiple of $n$, lies in $[-n,n]$,
and is odd. It is therefore $n$ or $-n$, forcing all increments to have
the same sign.
\end{proof}

\begin{lemma}[Inequality link]\label{lem:link}
A path of length $n-2$ has a homomorphism to $C_n$ with endpoint images
$x,y$ if and only if $x\ne y$.
\end{lemma}
\begin{proof}
The possible integer displacements of a walk of that length are
\[
 -(n-2),\;-(n-4),\;\ldots,\;n-4,\;n-2.
\]
These $n-1$ integers give distinct residues modulo $n$: a difference is
$2j$ with $0<|j|<n$, and $n$ is odd. None is zero modulo $n$, since each
is odd and has absolute value less than $n$. Thus they give exactly the
nonzero residues, and every listed displacement is realised by an
appropriate sequence of forward and backward steps.
\end{proof}

A \emph{link} below means a path of length $n-2$ whose internal vertices
are private. Different links may share endpoints, but no internal vertices.

\section{The reduction}\label{sec:reduction}
An instance of List Colouring consists of a graph $F$ and lists
$L(v)\subseteq\{0,\ldots,q-1\}$. It asks for a map $c$ with
$c(v)\in L(v)$ for every vertex and $c(u)\ne c(v)$ for every edge $uv$.
Relabelling the palette is harmless. Choose the least odd integer
$n\geq\max\{5,q+1,|V(F)|\}$, and regard the lists as subsets of $\Z/n\Z$.

\Needspace{5\baselineskip}
Construct $G$ as follows.
\begin{enumerate}
\item Introduce a vertex $h_v$ for every $v\in V(F)$ and two further
vertices $A,B$, with edge $AB$.
\item For every pair $(v,d)\in V(F)\times\Z/n\Z$, introduce a copy
$R_{v,d}$ of $C_n$, identifying its coordinates $0,1$ with $A,B$,
respectively. All other vertices of these cycles are private.
\item If $d\notin L(v)$, add a link from coordinate $d$ of $R_{v,d}$ to
$h_v$. This is the only link belonging to that reference copy.
\item For every edge $uv\in E(F)$, add one link from $h_u$ to $h_v$.
\end{enumerate}
There are no other edges. In particular, original edges of $F$ become
links, not edges of $G$. Copies $R_{v,d}$ with $d\in L(v)$ have no domain
link; retaining these harmless copies makes the finite vertex type in
Lean uniform.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm,y=1cm,
  vertex/.style={circle,draw,fill=white,inner sep=1.6pt,line width=.6pt},
  link/.style={densely dashed,line width=.85pt},
  every node/.style={font=\small}]
  \coordinate (A) at (0,0);
  \coordinate (B) at (2,0);
  \coordinate (r2) at (2.4,1.5);
  \coordinate (r3) at (1,2.3);
  \coordinate (r4) at (-.4,1.5);
  \coordinate (s2) at (2.4,-1.5);
  \coordinate (s3) at (1,-2.3);
  \coordinate (s4) at (-.4,-1.5);
  \coordinate (v) at (5,0);
  \coordinate (u) at (8,0);
  \draw[line width=1.2pt] (A)--(B);
  \draw (B)--(r2)--(r3)--(r4)--(A);
  \draw (B)--(s2)--(s3)--(s4)--(A);
  \draw[link] (r2)--(3.3,1)--(4.2,.5)--(v);
  \draw[link] (s3)--(3,-2.3)--(4.5,-1.4)--(v);
  \draw[link] (v)--(6,0)--(7,0)--(u);
  \foreach \p in {(3.3,1),(4.2,.5),(3,-2.3),(4.5,-1.4),(6,0),(7,0)}
    \node[vertex] at \p {};
  \node[vertex,label=left:{$A\mapsto0$}] at (A) {};
  \node[vertex,label=below right:{$B\mapsto1$}] at (B) {};
  \node[vertex,label=above right:{$2$}] at (r2) {};
  \node[vertex,label=above:{$3$}] at (r3) {};
  \node[vertex,label=above left:{$4$}] at (r4) {};
  \node[vertex,label=right:{$2$}] at (s2) {};
  \node[vertex,label=below:{$3$}] at (s3) {};
  \node[vertex,label=below left:{$4$}] at (s4) {};
  \node[vertex,label=above:{$h_v$}] at (v) {};
  \node[vertex,label=above:{$h_u$}] at (u) {};
  \node at (1,1.1) {$R_{v,2}$};
  \node at (1,-1.1) {$R_{v,3}$};
  \node[align=center] at (4.8,1.65) {domain links\\exclude $2$ and $3$};
  \node[align=center] at (6.5,-.8) {edge link\\enforces $f(h_v)\ne f(h_u)$};
\end{tikzpicture}
\caption{Part of the construction for target $C_5$. Solid edges form two
reference cycles sharing $AB$. After normalising $A,B$ to $0,1$, their
private vertices have the indicated images. Each dashed link has three
edges and two private internal vertices; it forces its endpoint images
to differ. The remaining reference copies and domain links are omitted.}
\label{fig:construction}
\end{figure}

In Figure~\ref{fig:construction}, take $L(v)=\{0,1\}$ and $L(u)=\{1,2\}$.
The link from coordinate $2$ allows image $0$ at $h_v$ via the walk
$2,3,4,0$. It excludes image $2$ because $C_5$ has no closed walk of length
three. The other domain links enforce the remaining exclusions, and the
link between the hubs requires different colours.

\par\medskip\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{lem:equivalence}
The instance $(F,L)$ is list-colourable if and only if $G\to C_n$.
\end{lemma}
\begin{proof}
Given a homomorphism, compose it with a target automorphism to place $A,B$
at $0,1$. By Lemma~\ref{lem:rigid}, every reference cycle then maps
coordinatewise to $C_n$. Lemma~\ref{lem:link} says that the domain links
exclude exactly the residues outside $L(v)$ from the image of $h_v$.
The links corresponding to edges of $F$ force adjacent vertices to have
different images. Thus $v\mapsto f(h_v)$ is a list colouring.

Conversely, given a list colouring, map each $h_v$ to its colour and every
reference cycle coordinatewise. Each link has distinct endpoint images,
so Lemma~\ref{lem:link} extends the map over it. Private interiors make
these extensions independent.
\end{proof}
\end{minipage}\par

\subsection{Treewidth}\label{sec:treewidth}
Deleting $A,B$ from $G$ exposes a subdivision of $F$, trees attached
at single hubs, and separate tree components. Subdivision preserves treewidth,
and adding these trees raises it to at most $\max\{\tw(F),1\}$, giving
$\tw(G-\{A,B\})\leq\max\{\tw(F),1\}$. Adding the two anchors yields
$\tw(G)\leq\max\{\tw(F)+2,3\}$. We give an explicit certificate construction
so the same bound holds for supplied decompositions within the claimed resources.

Let $J$ contain the reference cycles, the hubs with the original edges of
$F$, and a direct edge from coordinate $d$ of $R_{v,d}$ to $h_v$ for every
pair $(v,d)$, including allowed colours. Root the private reference path
$2,\ldots,n-1$ at coordinate $d$ when $d\geq2$, and at coordinate $2$
otherwise. Attach this root to $h_v$, allowing an extra edge when needed.
The resulting graph of hubs and private paths contains $J-\{A,B\}$ and
is obtained from $F$ by attaching rooted trees at single vertices.

Keep the input bags. For each new vertex $x$, add the bag
$\{x,\operatorname{parent}(x)\}$ below its parent's bag, attaching a root
bag to an input bag containing its hub. These are bags of size at most
two. Add $A,B$ to every bag. The resulting decomposition of $J$ has width
at most $\max\{w+2,3\}$: old bags have size at most $w+3$, and new bags
have size at most four.

Delete unused direct domain edges and replace each required domain or
original edge $ab$ by its link. Subdivision uses bags of size three:
for internal vertices $x_1,\ldots,x_t$, attach the chain
$\{b,a,x_1\},\{b,x_1,x_2\},\ldots,\{b,x_{t-1},x_t\}$ at a bag containing
$a,b$. Vertex occurrences stay connected and all edges are covered.
The width remains at most $\max\{w+2,3\}$.

\subsection{Pathwidth}\label{sec:pathwidth}
Use the same auxiliary graph $J$ as in Section~\ref{sec:treewidth}.
Its direct domain edges for allowed colours can only help provide a
decomposition for the eventual source.

Given a path decomposition of $F$ of width $p$, add $A,B$ to every bag.
At the first bag containing $h_v$, process all its reference cycles
serially, retaining that enlarged bag. Traverse each reference cycle
using a window of two consecutive private vertices. Every direct domain
edge is covered when its reference vertex is in the window, since $h_v$
is retained. This gives a path decomposition of $J$ of width at most
$p+4$.

When the endpoints of an edge share a bag, subdividing that edge into an
arbitrarily long path raises pathwidth by at most two: retain that bag
and sweep the new path, with at most two consecutive internal vertices
present at once. Process all subdivisions serially at their owning bags.
Delete the unused direct domain edges and subdivide the required domain
and original edges into links. Vertex intervals and edge coverage are
preserved, giving $\pw(G)\leq p+6$. This conservative bound is the one
formalised in Lean.

\subsection{Feedback vertex sets}\label{sec:feedback}
Let $S$ be a feedback vertex set of $F$. Delete
\[
 S'=\{h_v:v\in S\}\cup\{A,B\}
\]
from $G$. The original-edge links form a subdivision of $F-S$, together
with pendant or detached path fragments from edges incident with $S$.
This is a forest. Every reference cycle minus $A,B$ is a path. Its single
optional domain link attaches it to at most one surviving hub, or leaves
pendant or detached fragments when an endpoint was deleted. Such
attachments cannot create a cycle. Thus $S'$ is a feedback vertex set
and $|S'|=|S|+2$.

\subsection{Exact parameter transfer}
\begin{proposition}\label{prop:exact}
For the padded construction, $K_2\vee F$ is a minor of $G$, where the join
adds two adjacent vertices adjacent to every vertex of $F$.
If $F$ contains an edge, then
\[
 \tw(G)=\tw(F)+2,\qquad \fvs(G)=\fvs(F)+2.
\]
For every nonempty $F$, also $\pw(F)+2\leq\pw(G)\leq\pw(F)+6$.
\end{proposition}
\begin{proof}
Since $q<n$, residue $n-1$ is forbidden at every hub. For each $v$, take
the copy $R_{v,n-1}$ and contract its entire private path and domain link
into $h_v$. Its edges to coordinates $0$ and $1$ become $h_vA$ and $h_vB$.
These private paths and link interiors are disjoint for distinct hubs.
Retain $AB$, contract the original-edge links to edges, and discard the
unused pieces. This produces $K_2\vee F$ without identifying hubs.

For nonempty $F$, the standard join identity gives
$\tw(K_2\vee F)=\tw(F)+2$. Every chordal completion of the join restricts
to one of $F$, and every chordal completion of $F$ extends to the join;
adjoining the two universal vertices increases the maximum clique size by two.
Minor monotonicity supplies the lower bound,
and the upper bound in Section~\ref{sec:treewidth} matches it when $F$
has an edge.

Write $k=\fvs(F)$, $c=\operatorname{vc}(F)$ for its vertex cover number,
and $m=|V(F)|$. Deleting both, exactly one, or neither of the two new
vertices gives, respectively,
\[
 \fvs(K_2\vee F)=\min\{k+2,c+1,m\}.
\]
Indeed, with one new vertex surviving, the remaining vertices of $F$
must be independent; with both surviving, no vertex of $F$ may survive.
When $F$ has an edge, $k\leq c-1$: retain one vertex of a minimum vertex
cover, leaving a star and isolated vertices after deleting the others.
Also $k\leq m-2$, by retaining the endpoints of an edge. Thus the displayed
minimum is $k+2$. Feedback vertex number is minor-monotone, so the existing
upper bound $\fvs(G)\leq k+2$ is exact.

Finally, $\pw(K_2\vee F)=\pw(F)+2$ for nonempty $F$.
Indeed, restricting any path decomposition of the join to $F$ gives a bag
with at least $\pw(F)+1$ input vertices. Their occurrence intervals and
those of the two universal vertices pairwise intersect. By the Helly
property for intervals, some bag contains all these vertices, giving the
lower bound. Adding the universal vertices to every input bag gives equality.
Minor monotonicity and Section~\ref{sec:pathwidth} now give the bounds for $G$.
\end{proof}
The minor argument uses a common missing colour, supplied by palette padding.
The upper bounds also cover edgeless and empty inputs.

\subsection{Size and construction resources}
Write $m=|V(F)|$, $e=|E(F)|$, and
$f=\sum_v(n-|L(v)|)$. The exact source size is
\begin{equation}\label{eq:size}
 |V(G)|=m+2+mn(n-2)+(e+f)(n-3)
 \leq 2+m+mn^2+(mn+m^2)n.
\end{equation}
Since $n=O(q+m+1)$, the output size is polynomial in the explicit input size.
Here the palette may be taken to contain only colours occurring in the
lists: order the distinct labels by first occurrence in the input and
replace each by its rank. Repeated scans compute these ranks in logarithmic
space, so $q$ is bounded by the input length even if the original labels
are large binary integers.

Vertices and bags are named by a constant number of polynomially bounded
indices. Each gadget is processed at the first input bag covering its
attachment, found by rescanning the input. In the path construction the
intermediate bag stream can likewise be regenerated on demand.
Appendix~\ref{app:cert} gives the enumeration and its bag counts. The
transducer uses logarithmic workspace and polynomial time, completing
the proof of Theorem~\ref{thm:transfer}.

\subsection{Sparse sources and large girth}\label{sec:sparse}
\begin{proposition}\label{prop:sparse}
The source $G$ is 2-degenerate. If $F$ is nonempty, its girth is exactly $n$.
\end{proposition}
\begin{proof}
Repeatedly remove internal vertices of links, all of which have degree
at most two in the remaining graph. Then remove the private reference
vertices, again of degree at most two. Only $AB$ and isolated hubs remain.
This gives a degeneracy ordering.

Before adding links, the nontrivial component consists of $n$-cycles sharing
only the edge $AB$; its shortest cycle has length $n$. Every link joins
different components of this base graph, so a cycle using a link must
use at least two links. Their private interiors force it to traverse
each link in full, giving length at least $2(n-2)\geq n$. A reference
cycle of length $n$ exists whenever $F$ has a vertex.
\end{proof}
The choice $m\leq n$ gives a quantitative girth bound.
By~\eqref{eq:size},
$|V(G)|\leq 2+n+n^3+2n^3\leq4n^3$ for $n\geq5$.
Thus for every nonempty input the girth is at least $(|V(G)|/4)^{1/3}$.
To impose any additional fixed lower bound on the girth, include it in the
maximum defining $n$. The target length remains polynomial in the input size,
and all width and feedback bounds continue to hold.

The output is also connected. Since $n\geq q+1$, residue $q$ is outside
every input list. Each hub therefore has a domain link to the reference
component containing $AB$. Every remaining vertex lies in a reference
copy or a link. For empty $F$, the output is simply $AB$. This explains
the strict palette padding in the choice of $n$.

\subsection{Amplifying the girth by odd subdivision}\label{sec:amplify}
Write $S_t(G)$ for the graph obtained by replacing each edge of $G$ by a
path of $t$ edges with private internal vertices. The following equivalence
also follows from the circular-colouring theory of odd
subdivisions~\cite{ht2014}. We give an explicit projection because the
reduction changes both the source and the target.

\begin{lemma}\label{lem:subdivision}
For odd $n\geq3$ and positive odd $t$,
\[
  S_t(G)\to C_{tn}\quad\Longleftrightarrow\quad G\to C_n .
\]
\end{lemma}
\begin{proof}
Given $G\to C_n$, send an original vertex of colour $i$ to $ti$ in
$C_{tn}$. Consecutive colours in $C_n$ give endpoints of a $t$-edge arc
in $C_{tn}$. Map each replacement path along this arc.

Conversely, define a map from the residues modulo $tn$ to those modulo $n$
by writing an integer lift as $qt+r$, $0\leq r<t$, and putting
\[
  \pi(qt+r)=q+(r\bmod 2)\pmod n .
\]
Changing the lift by $tn$ changes $q$ by $n$. The endpoints of a $t$-step
walk have lifts at odd distance $d\leq t$. Order these lifts increasingly.
If they are in the same block of length $t$, their remainders have
opposite parities and their images differ by one. If they lie in successive
blocks, their remainders differ by $d-t$, which is even. Now the block
indices differ by one, so again the images are adjacent. Applying $\pi$ to
the images of the original vertices of $G$ proves the reverse implication.
\end{proof}

\begin{proposition}\label{prop:amplify}
For every fixed $0<\varepsilon<1$, the reduction on nonempty inputs
can output a connected, 2-degenerate graph of order $N$ and girth
$\Omega(N^{1-\varepsilon})$. Its shortest cycle has odd length equal to
the new target length. Subdivision preserves the feedback vertex number
and treewidth of the reduction graph and adds at most two to the width
of its supplied path decomposition.
\end{proposition}
\begin{proof}
Let $M=|V(G)|$ before subdivision. Fix an integer $a\geq1$ with
$a/(a+1)\geq1-\varepsilon$, and set $t=2M^a+1$.
Each cycle traverses its replacement paths in full, so subdivision
multiplies every cycle length by $t$. Proposition~\ref{prop:sparse} thus
gives girth $tn$, witnessed by an odd cycle. A 2-degenerate graph has
at most $2M$ edges, whence
\[
 N=M+(t-1)|E(G)|\leq 2tM=O(M^{a+1}),\qquad
 tn\geq t=\Omega(N^{a/(a+1)}).
\]
The new graph is connected. Remove the new degree-two vertices first, then the original vertices,
which are now isolated. This gives a 2-degeneracy ordering.

Every original feedback vertex set still hits every cycle. Conversely,
replace each selected internal vertex by an endpoint of its original
edge. Every original cycle lifts to a cycle and is hit by the resulting
set. Contracting the replacement paths recovers $G$ as a minor.
For the treewidth upper bound, attach a chain of bags of size three for
each subdivided edge as in Section~\ref{sec:treewidth}. Here $G$ contains
a cycle and hence has treewidth at least two. For pathwidth, retain the
first bag containing the two endpoints and sweep the replacement paths
assigned to that bag one at a time, keeping at most two internal vertices
at once. For fixed $a$, counters for edges, bags and positions along a
path all use logarithmic space, and the output has polynomial length.
Lemma~\ref{lem:subdivision} transfers the decision equivalence.
\end{proof}

\section{Complexity consequences}\label{sec:complexity}
XNLP consists of problems decidable nondeterministically in time
$f(k)N^{O(1)}$ and space $f(k)\log N$, where $N$ is the input length.
XALP permits, in addition, an auxiliary stack with access only to its top;
it has an equivalent characterisation by alternation with bounded total
computation-tree size~\cite{bgns2024,bggpp2022}. We use parameterised
logspace reductions, with workspace $f(k)+O(\log N)$.

\subsection{List Colouring with a feedback vertex set}
\begin{theorem}\label{thm:list-feedback}
List Colouring is W[SAT]-hard parameterised by feedback vertex number,
even when the input includes a set of $k$ vertices whose deletion leaves a tree
and the parameter is $k$.
\end{theorem}
\begin{proof}
Weighted Antimonotone Satisfiability asks whether an AND/OR formula
with leaves $\neg x$, for $x$ in a set $X$ of variables, is satisfied by
setting exactly $k$ variables true. It is W[SAT]-complete
\cite[Theorem~4.1(ii)]{adf1995}. Use its formula tree, with a separate
vertex for every literal occurrence, including repeated occurrences of the
same variable. For $k>|X|$, output one vertex with an empty list and
an empty deletion set. Henceforth assume $k\leq |X|$.

Take the tree edges and add a clique $S$ of $k$ selectors, each with list
$X$. Join every literal vertex to every selector. A colouring of the clique
chooses a set $U\subseteq X$ of exactly $k$ true variables. Assign the
following \emph{active} colours to the tree vertices.
\begin{itemize}
\item an AND gate $u$ has one colour $a_u$;
\item an OR gate $u$ has a colour $a_{u,v}$ for each child $v$;
\item a leaf $\neg x$ has colour $x$.
\end{itemize}
All gate colours are distinct and disjoint from $X$. The list at the root
contains only its active colours. At every other vertex $v$ add one
\emph{inactive} colour, namely $a_u$ when its parent $u$ is an AND gate
and $a_{u,v}$ when its parent is an OR gate.

Fix the selector colours. At a leaf $\neg x$, the active choice is
available precisely when $x\notin U$. On a tree edge $uv$ from parent to
child, the only colour shared by the two lists is the child's inactive
colour. Hence an active AND gate forces every child to be active, and an
OR gate coloured $a_{u,v}$ forces child $v$ to be active. Induction from
the leaves shows that every active vertex represents a true subformula.
The root must be active, including when the formula consists of one literal.

Conversely, start at the root of a true formula. At a required AND gate
use its active colour and require every child. At a required OR gate choose
a true child, use its corresponding colour, and require that child alone.
Colour each required leaf $\neg x$ with $x$ and all unrequired vertices
with their inactive colours. The required leaves avoid all selector colours;
on each tree edge the parent uses the child's inactive colour exactly when
it requires that child. This gives a proper list colouring.

Deleting the selectors leaves the original formula tree. For a tree of $t$
nodes with $\ell$ leaves, the graph has $t+k$ vertices and
$t-1+\binom{k}{2}+k\ell$ edges. Gate colours can be named by their node
and child indices. Given the formula as a node table with parent pointers,
counters and input scans enumerate the lists and edges in logarithmic space.
The supplied deletion set has size $k$, so the minimum feedback vertex
number is also bounded by the input weight.
\end{proof}

\paragraph{Transferring hardness to cycles.}
Apply Theorem~\ref{thm:transfer} to the two published width lower bounds
and to Theorem~\ref{thm:list-feedback}. The transformed decompositions
have the claimed widths. The $k$ selector hubs and the two anchors give
a supplied feedback set of size $k+2$.
We may adjoin a single isolated vertex with a singleton list to ensure a
nonempty input, extending a supplied decomposition by a singleton bag.
Proposition~\ref{prop:amplify} gives the asserted girth restriction
with the same feedback set and at most two more vertices per path bag.
The resulting graph has a shortest cycle of odd length equal to the target
length. By the equivalence in the introduction, discarding the target
proves the same hardness for core recognition. These graphs have chromatic
number three, by 2-degeneracy and the presence of an odd cycle.

\subsection{Membership}
We first bound the target length so that binary encoding does not increase
the resources needed by the algorithms.

\begin{lemma}[Capping the target length]\label{lem:cap}
Let $m=|V(G)|$ and let $n\geq5$ be odd. If $n>m$, then $G\to C_n$ if and
only if $G$ is bipartite. Setting $n'=\min\{n,2m+5\}$ preserves whether
$G\to C_n$. The binary encoding of $n$ can be transformed to the unary
encoding of $n'$ in logarithmic space, leaving $G$ unchanged.
\end{lemma}
\begin{proof}
An odd closed walk of length $t$ in $C_n$ has an odd integer displacement
that is a multiple of $n$, so $t\geq n$. A nonbipartite graph on $m$
vertices contains an odd cycle of length at most $m$, precluding a
homomorphism to $C_n$ when $n>m$. Conversely, a bipartition maps to any
edge of $C_n$.

If the cap changes the target, both $n$ and $n'$ exceed $m$, so the
preceding equivalence applies to both. The cap is odd and at least five.
Scan the binary digits of $n$ with an accumulator saturated at $2m+5$;
then emit its value in unary. The counter uses $O(\log(m+2))$ bits and
the output has $O(m+1)$ symbols. Input validity, including oddness, can
also be checked by scans. No source parameter or supplied decomposition
changes.
\end{proof}

By Lemma~\ref{lem:cap}, first replace a binary target length by its
linear-size cap. In the membership arguments below, $n$ denotes this
capped length, so target vertices have $O(\log N)$-bit identifiers and
all loops over the target take polynomial time.

We first isolate the common correctness argument. A bag assignment is a
map $a_t:B_t\to V(H)$ that preserves every graph edge with both endpoints
in $B_t$.

\begin{lemma}[Gluing bag assignments]\label{lem:bags}
For a tree decomposition $(T,(B_t))$ of $G$, a homomorphism $G\to H$
exists if and only if there are bag assignments that agree on
$B_s\cap B_t$ for every edge $st$ of $T$.
\end{lemma}
\begin{proof}
A homomorphism restricts to such assignments. Conversely, if a vertex
$v$ occurs in two bags, every bag on the unique path between them also
contains $v$. Agreement across adjacent bags therefore gives a single
image for $v$, independent of the chosen occurrence. Vertex coverage
defines this map on all of $G$, and edge coverage makes it a homomorphism.
\end{proof}

\paragraph{Supplied width.}
On a path, guess one bag assignment at a time and check its internal edges
and agreement with the preceding bag. On a rooted tree, visit children in
depth-first order. Save the parent assignment, bag index and next-child
index on the auxiliary stack before descending, then restore them on return.
Every sibling thus sees the same parent assignment. Lemma~\ref{lem:bags}
proves correctness in both cases. At most two assignments occupy the work
tape, using $O((w+1)\log N)$ bits for width $w$ and input length $N$.
Each bag and tree edge requires only polynomially many input scans.
This gives XNLP membership on paths and XALP membership on trees.
Appendix~\ref{app:cert} gives the preliminary logspace certificate check.

\paragraph{Feedback vertex number.}
A parameterised problem is in W[P] if a nondeterministic Turing machine
decides it in time $f(k)N^{O(1)}$ with at most $f(k)\log N$ nondeterministic
steps~\cite[Chapter~3]{flumgrohe2006}. Let $k=\fvs(G)$. Compute a minimum
feedback vertex set $S$ deterministically in time
$f(k)N^{O(1)}$~\cite{cygan2015}. Guess an image in $\Z/n\Z$ for every vertex
of $S$, using $k\lceil\log_2 n\rceil$ nondeterministic bits, and reject
unless the guess preserves the edges inside $S$. The graph $G-S$ is a
forest; root each of its trees. For a vertex $x$ of $G-S$ and a residue
$a$, call $(x,a)$ \emph{feasible} if $a$ is adjacent in $C_n$ to the guessed
image of every neighbour of $x$ in $S$, and every child $y$ of $x$ has a
feasible pair $(y,b)$ with $b$ adjacent to $a$. Feasibility is computed from
the leaves upwards in polynomial time, and the guess extends to a
homomorphism exactly when every root has a feasible pair. This proves
membership in W[P].

This membership result also follows from the Binary CSP upper
bound~\cite[Theorem~2]{bgp2023}, since the standard encoding preserves the
constraint graph. For both List Colouring and the input-cycle problem, the
remaining feedback-number gap is between W[SAT]-hardness and W[P]-membership.

\paragraph{Core recognition.}
For the width algorithms, guess an odd $3\leq\ell\leq|V(G)|$ and verify
$C_\ell\to G$ by guessing a closed walk of length $\ell$ in logarithmic
space. Then check $G\to C_\ell$ with the corresponding bag algorithm.
For W[P], reject bipartite graphs and compute the odd girth deterministically
in polynomial time before guessing the feedback-set images. The odd girth
is the minimum distance between the two copies of any one vertex in the
bipartite double cover, since this is the minimum length of an odd closed
walk. This completes the proof of Theorem~\ref{thm:main}.

\begin{remark}[Fixed target]\label{thm:fixed}
For fixed odd $q\geq5$, enumerating all assignments on a supplied feedback
set of size $s$ takes $O^*(q^s)$ time, where $O^*$ suppresses polynomial
factors. Conversely, an $O^*(b^s)$ algorithm for $C_q$ yields the same
bound for List Colouring on $q$ colours. At $n=q$
the decision equivalence holds for arbitrary lists, and the supplied set
grows by two, costing a factor $b^2$ for fixed $b>1$. This transfer is
unconditional.
\end{remark}

\begin{remark}[Forest targets]
If a target forest has an edge, its sources are exactly the bipartite
graphs. A nonempty edgeless target accepts precisely edgeless sources,
and an empty target accepts only the empty source. Thus at target
treewidth one the problem is polynomial-time decidable.
\end{remark}

\section{Circular colouring by feedback edge number}\label{sec:edge-alg}
For $p\geq2q\geq2$, the circular clique $K_{p/q}$ has vertex set
$\Z/p\Z$. Two colours are adjacent when their difference lies in the
integer interval $[q,p-q]$ modulo $p$. Thus $K_{(2k+1)/k}$ is
isomorphic to $C_{2k+1}$, since its two steps are $\pm k$ and $k$ is
coprime to $2k+1$. Write $N=|V(G)|$ and $r=|E(G)|-N+c$, where $c$
is the number of connected components. This \emph{feedback edge number}
counts the edges outside a spanning forest.

\begin{theorem}\label{thm:edge-alg}
For positive $p,q$ given in binary with $p\geq2q$, deciding
$G\to K_{p/q}$ takes $2^{O(r)}|I|^{O(1)}$ time and polynomial space,
where $|I|$ is the input length. The exact circular chromatic number of
$G$ can be computed within the same bounds.
\end{theorem}
\begin{proof}
On an oriented chain of $L$ edges, every step contributes an arbitrary
integer in $[q,p-q]$. The possible sums are all integers in
\[
                 [Lq,L(p-q)].
\]
Indeed, start each step at $q$ and distribute any desired excess of at most
$L(p-2q)$ among the steps. Reduction modulo $p$ gives exactly the feasible
endpoint differences. In particular a component that is a cycle of length
$L$ is feasible if and only if this interval contains a multiple of $p$.

Repeatedly remove vertices of degree at most one. Any colouring extends
back across these deletions, since every target colour has a neighbour.
Test pure cycle components as above. In each other remaining component,
suppress the maximal degree-two chains, retaining their lengths and any
resulting loops or parallel edges. The multigraph has minimum degree
three and its original feedback edge number $r_i$. With $b$ vertices
and $e$ edges it satisfies $3b\leq2e$ and $e=b+r_i-1$, hence
$e\leq3(r_i-1)$. Altogether there are at most $3r$ chains.

For a chain directed from $u$ to $v$, put $w=L(p-2q)$ and let
$a\in[0,p-1]$ represent $Lq\bmod p$. If $w\geq p-1$ every residue is
possible. Otherwise, using representatives $0\leq x_v<p$, the permitted
integer differences $x_v-x_u$ form the nonempty intersections
\[
 [1-p,p-1]\ \cap\ [a+jp,a+w+jp],\qquad j\in\{-2,-1,0\}.
\]
For a loop the difference is zero. Enumerate one interval per constrained
chain. Each chosen interval $[A,B]$ gives two difference constraints
$x_v-x_u\leq B$ and $x_u-x_v\leq-A$. Express the coordinate bounds relative
to a common variable, which may be translated to zero. A branch is feasible
exactly when the constraint digraph has no negative cycle. In that case
shortest distances from a new source of zero-weight arcs give integral
coordinates. The chain criterion extends the endpoint colours independently
across their private interiors. Conversely any colouring selects a feasible
branch. The $3^{3r}$ branches can be processed sequentially. All weights,
including $L(p-q)$, have polynomial bit length.

For a graph with an edge, $\chi_c(G)$ is the least feasible ratio $p/q$.
Vince's finite-attainment theorem gives a minimiser with $p\leq N$
for connected graphs~\cite[Theorem~3]{vince1988}. For a disjoint union
take the maximum over components, since circular colourability is
monotone in the ratio~\cite{zhu2001}. Test the $O(N^2)$ pairs with
$1\leq q\leq p/2$ and $p\leq N$ and return the least feasible ratio by
integer comparison. We use the usual chromatic conventions $1$ for a
nonempty edgeless graph and $0$ for the empty graph.
\end{proof}

The theorem includes homomorphism to an input odd cycle. For recognition,
reject bipartite graphs and apply the threshold test at
$p=h,\ q=(h-1)/2$, where $h$ is the odd girth.

\begin{corollary}\label{cor:degree}
Computing $\chi_c(G)$ and deciding both problems of Theorem~\ref{thm:main}
are fixed-parameter tractable for feedback vertex number plus maximum degree.
\end{corollary}
\begin{proof}
Deleting all edges incident with a minimum feedback vertex set leaves a
forest. Thus $r\leq\Delta(G)\fvs(G)$, and Theorem~\ref{thm:edge-alg}
needs only the graph as input.
\end{proof}

\begin{corollary}\label{cor:relative-girth}
On graphs of order $N$ and finite girth $g$, computing $\chi_c(G)$ and
solving both problems of Theorem~\ref{thm:main} take
$2^{O((N/g)^2)}|I|^{O(1)}$ time. The running time is polynomial whenever
$g=\Omega(N\log\log N/\log N)$.
\end{corollary}
\begin{proof}
Write $D=N/g$. We first bound $r$ for every $D$.
Discard tree components, which contribute zero to $r$. Put
$s=\lfloor(g-3)/8\rfloor$. In each remaining component take a maximal
set of centres pairwise at distance greater than $2s$. The radius-$s$
balls about all centres are disjoint. Each contains at least $s+1$
vertices, since the component is connected and has at least $g$ vertices.
Thus the total number of centres is at most $N/(s+1)=O(N/g)$.

Maximality puts every vertex within distance $2s$ of a centre.
Simultaneous breadth-first search from the centres partitions the graph
into rooted trees of radius at most $2s$. Contract the tree edges.
An extra edge internal to a tree would close a cycle of length at most
$4s+1$. Two edges joining the same pair of trees would, with the paths
in the two trees, form a cycle of length at most $8s+2$. Both lengths
are less than $g$. Hence the contraction gives a simple graph on
$O(N/g)$ vertices. Each tree-edge contraction preserves $r$, so
$r=O(D^2)$. Theorem~\ref{thm:edge-alg} gives the first time bound.

To obtain the polynomial range, suppose $D=O(\log N/\log\log N)$.
Then $r=O(D^2)=O(\log^2 N)$. Connect the original components by bridges,
giving a simple graph of the same girth with $N+r-1$ edges. For $r\geq3$,
the girth bound of Bollob\'as and Szemer\'edi~\cite{bs2002} gives
$g=O((N+r)\log r/r)$. Since $N+r=O(N)$, we obtain
$r=O(D\log r)=O(\log N)$. Theorem~\ref{thm:edge-alg} now takes polynomial
time, as it also does for $r<3$.
\end{proof}

The girth bound counts all cycles. For core recognition a companion
algorithm~\cite{longnote} gives polynomial time already at \emph{odd}
girth $\Omega(N/\log N)$, by using the odd girth as the target length.
For an independently supplied target, its length can be much smaller
than the source girth. The case of girth $\Omega(N/\log N)$ and unrestricted
odd target length remains open in these bounds.

\appendix
\section{Encoding and checking decompositions}\label{app:cert}
\paragraph{Emitting the graph.}
Let $N$ denote the length of the explicitly encoded input, including any
supplied decomposition. Give output vertices identifiers consisting of a
type tag and a constant number of indices: an original vertex, a residue,
a reference position, or an original edge and a link position. All indices
are polynomially bounded in $N$, so an identifier occupies $O(\log N)$
bits. Nested counters enumerate the vertices and edges. List membership
and original adjacency are decided by rescanning the input; original
edges are emitted once, in increasing endpoint order. If consecutive
integer identifiers are required, the rank of a tuple can be recomputed
by enumerating its predecessors. Output $n$ in binary; the corresponding
cycle can also be enumerated explicitly.
Neither an adjacency table nor a list of output vertices is stored.

\paragraph{Emitting a tree decomposition.}
Fix an order on the input bags. A reference gadget belongs to the first
bag containing $v$; an original-edge link belongs to the first bag
containing both endpoints. Such an owning bag exists by vertex or edge
coverage and can be found by scans.

The reference-path root has coordinate $r=\max\{2,d\}$. Its bag has
parent the owning input bag; the bag at any other private coordinate $j$
has parent $j+1$ if $j<r$, and $j-1$ if $j>r$, within the same copy.
Its vertex parent follows the same rule, except that the root's vertex
parent is $h_v$. Emit the input bags with $A,B$ added, and the reference
bags $\{A,B,x,\operatorname{parent}(x)\}$. These formulas require only
coordinate comparisons and give the decomposition of $J$ directly.

A required direct domain edge belongs to its copy's root bag when $d\geq2$,
and to its owning input bag when $d=0$ or $d=1$. An original edge belongs
to its owning input bag. Emit each subdivision chain of size-three bags
from Section~\ref{sec:treewidth} at that bag. Parents within a chain are
consecutive indices, so both bags and decomposition edges can be emitted
without a general forest traversal.

\paragraph{Emitting a path decomposition.}
Implement the two stages of Section~\ref{sec:pathwidth} in order.
For each input bag, emit its enlargement by $A,B$, followed by the
reference windows for vertices whose first occurrence is that bag.
Order these windows by vertex, residue, and reference position. This
is an explicit stream of bags for $J$. For each required link, find
the first bag of this stream containing its endpoints by regenerating
the stream. At that bag insert the link's consecutive internal-vertex
windows, retaining the whole bag of $J$. Order links with the same
owning bag by their identifiers. The intermediate stream need not be
stored: its bags and their contents can be recomputed by counters and
input scans.

If the input decomposition has $b$ bags, either construction uses
$O(b+mn^2+(e+f)n)$ output bags. Every bag is emitted one vertex at a
time, and each owning-bag query stores only indices and membership flags.
The enumerations have a fixed number of nested loops over polynomially
bounded ranges. Consequently the transducer uses $O(\log N)$ workspace,
polynomial time, and polynomial output length, independently of the
input width.

\paragraph{Checking the certificate.}
The algorithms do not assume valid decompositions as a promise.
We encode a tree by a designated root and one parent
pointer for every other bag. Reject out-of-range pointers and require
every bag to reach the root within $b$ steps, where $b$ is the number of
bags. This checks that the index graph is a tree using counters and
rescans.

For each graph vertex $v$, count its occurrence bags, say $a_v$, and
the tree edges with both endpoints among those bags, say $e_v$.
The induced index subgraph is a forest, so it is nonempty and connected
exactly when $a_v>0$ and $e_v=a_v-1$. Thus these counts check vertex
coverage and connected occurrences. Bag entries, duplicate entries,
bag sizes, and coverage of each graph edge are checked by scans.
For a path, check that every occurrence set is a nonempty interval.
These preliminary checks take logarithmic workspace and polynomial time.
No decomposition-finding algorithm is assumed.

\section{Lean verification}\label{app:lean}
The artifact uses Lean~4.35.0~\cite{deMouraUllrich2021} and
mathlib v4.35.0~\cite{mathlib2020}. It checks the weighted-formula and
List Colouring decision reductions, the supplied decomposition and
feedback-set transfers, their numerical bounds and matching lower bounds,
and the connection with odd-cycle cores. It also checks the original
source girth and size bounds, the endpoint projection for odd subdivision,
and the walk interval for an odd-cycle target. The circular-clique
generalisation, graph-level girth amplification, encodings and running
times are proved in the manuscript.

To reproduce the audit at revision \texttt{848545a}, run
\texttt{python3 scripts/check\_formalization.py} from the repository
root~\cite{artifact}. It builds the library, checks for proof admissions
and audits the principal declarations. \texttt{FORMALIZATION.md} indexes
the statements and the README gives commands for the finite checks.
Mathematical development, formalisation and drafting used AI assistance
under human direction.

\end{document}